\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stochastically larger households do not always make an epidemic larger}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathrm P}
\newcommand{\EE}{\mathrm E}
\newcommand{\HH}{\hat H}
\newcommand{\file}[1]{\texttt{#1}}

\title[Larger households and epidemics]{Stochastically larger households do not always make an epidemic larger}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In the households model of Ball, Britton and Neal (2025) an infected person makes $X_G$ contacts with random persons of
the whole population and $X_L$ contacts with random other members of the own household. For households of equal size they
proved that the probability of a major outbreak increases with the household size, and that the fraction of the population
infected in a major outbreak does so too if the generating function of $X_L$ is log-convex. They conjectured the same for
unequal households if the household size distribution increases stochastically. We show that the answer depends on how
household sizes are counted. If the distribution gives the fractions of all households that have each size, which is the
usual meaning, the conjecture is false, for example for sizes $1$ and $4$ against sizes $2$ and $4$, in equal numbers, with
Poisson numbers of contacts. The failure can be as strong as possible: almost everybody is infected in one population, while no
major outbreak is possible in the other one, although its households are stochastically larger. If the distribution gives the fractions of
all persons who live in households of each size, the conjecture is true, and this follows from lemmas of the three authors.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The model}

Let $(X_G,X_L)$ be a pair of random variables with values in $\{0,1,2,\dots\}$ and $0<\mu_G=\EE X_G<\infty$. They may depend on
each other. A large population is divided into households. A person who gets infected makes $X_G$ \emph{global} contacts, each
with a person chosen uniformly from the whole population, and $X_L$ \emph{local} contacts, each with a person chosen uniformly
from the other members of the own household. All choices are independent, and every person has an own independent copy of
$(X_G,X_L)$. A contacted person becomes infected if this has not happened before; otherwise the contact has no effect. Local
contacts of a person who lives alone have no effect. This is the model of Ball, Britton and Neal \cite{BBN}. It contains the
households models with constant contact rates of \cite{BMS}, in which $X_G$ and $X_L$ are mixed Poisson variables.

Consider one household of size $k$ in which one person is infected, and leave out infections from outside. Let $R_k$ be the
number of persons in this household who are infected in the end, the first one included, and let $C_k$ be the number of
global contacts that they make. Now draw the local contacts of all $k$ persons, infected or not. The \emph{susceptibility set}
of a person consists of this person and of all members of the household from whom a chain of local contacts leads to this
person. Let $S_k$ be its size. The probability that a chain leads from one given member to another one is the same for all
pairs, so
\begin{equation}\label{eq:means}
  \EE R_k=\EE S_k=:s_k,\qquad \EE C_k=\mu_Gs_k .
\end{equation}
The second equation holds because the event that a given person gets infected does not depend on the person's own contacts.

For example, let $X_L=1$ and $k=3$. The first person infects one of the two others. This person contacts the first one with
probability $\frac12$, and then $R_3=2$. Otherwise $R_3=3$. The susceptibility set of a person has size $1$ if the two others
contact each other, which has probability $\frac14$, and size $3$ otherwise. So $R_3$ and $S_3$ have different distributions
with the same mean $s_3=\frac52$.

\subsection{Households of different sizes}

Suppose that a fraction $\PP(H=k)$ of all households has size $k$, where $H$ is a random variable with finitely many values. A
person chosen uniformly from the population lives in a household of size $k$ with probability
\begin{equation}\label{eq:bias}
  \PP(\HH=k)=\frac{k\,\PP(H=k)}{\EE H},
\end{equation}
which defines a random variable $\HH$. Global contacts choose persons and not households. At the beginning almost every global
contact meets a new household, whose size is distributed as $\HH$, so the infected households form a branching process. The
mean number of global contacts made in one of them is
\begin{equation}\label{eq:R}
  R_*=\mu_G\sum_k\PP(\HH=k)\,s_k .
\end{equation}
A single infected person, chosen uniformly, causes a major outbreak with probability $\pi=1-\rho$, where $\rho$ is the smallest
solution in $[0,1]$ of
\begin{equation}\label{eq:pi}
  \rho=\sum_k\PP(\HH=k)\,\EE\rho^{C_k}.
\end{equation}
In a major outbreak a person escapes the infection if nobody in the susceptibility set is met by a global contact, and the
fraction $z$ of the population that is infected in the end is the largest solution in $[0,1]$ of
\begin{equation}\label{eq:z}
  1-z=\sum_k\PP(\HH=k)\,\EE e^{-\mu_GzS_k}.
\end{equation}
For equal households these are the equations (2.5) and (2.3) of \cite{BBN}. For the average over the size of the household of a random
person see \cite[Section~2.2]{BS}. We take \eqref{eq:pi} and \eqref{eq:z} as the definitions of $\pi$ and $z$. The left side of
\eqref{eq:z} minus the right side is a strictly concave function of $z$ that is $0$ at $z=0$, has the derivative $R_*-1$ there,
and is negative at $z=1$. So $z=0$ if $R_*\le1$, and if $R_*>1$, then $z$ is the only solution in $(0,1)$. Also $\pi>0$ if $R_*>1$,
and $\pi=0$ if $R_*\le1$, except if every infected household makes exactly one global contact.

\subsection{The conjecture}

For households of equal size $h$, Ball, Britton and Neal proved that $\pi$ increases with $h$ for every pair $(X_G,X_L)$
\cite[Theorem 2.2]{BBN}, and that $z$ increases with $h$ if the generating function $f(s)=\EE s^{X_L}$ is \emph{log-convex}, which
means that $\log f$ is convex on $[0,1]$ \cite[Theorem 2.3]{BBN}. All mixed Poisson variables have this property. For $X_L=1$ it
fails, and then households of size $2$ give a larger $z$ than households of size $3$ if $\mu_G=2$ \cite[Section 2.5.1]{BBN}. In
their discussion they conjectured a result for unequal households. A random variable $H_1$ is \emph{stochastically smaller} than
$H_2$ if $\PP(H_1>t)\le\PP(H_2>t)$ for all $t$. In our notation the conjecture is as follows.

\begin{conjecture}[Ball, Britton and Neal {\cite[Section 6]{BBN}}]\label{conj}
Let two populations have the same pair $(X_G,X_L)$ and the household size distributions $H_1$ and $H_2$, and let $H_1$ be
stochastically smaller than $H_2$. Then $\pi_1<\pi_2$, and if the generating function of $X_L$ is log-convex, then $z_1<z_2$.
\end{conjecture}

Here $\pi_i$ and $z_i$ belong to population $i$. The inequalities are meant for the case that major outbreaks are possible, since
otherwise $\pi_1=\pi_2=0$ and $z_1=z_2=0$.

The source speaks of household size distributions and does not say how the sizes are counted. So the conjecture can be read in
two ways.
\begin{enumerate}
\item[(H)] The distribution gives the fractions of all households that have each size. This is the usual meaning of the words. Two of
the authors use them in this way in \cite[Sections 2.1 and 5.3]{BBS}, see also \cite[Sections 2.1 and 5.3]{BS}. Then the conjecture is
about $H_1$ and $H_2$ as in \eqref{eq:bias}.
\item[(P)] The distribution gives the fractions of all persons who live in households of each size, often called the size-biased
distribution. Then the conjecture is about $\HH_1$ and $\HH_2$.
\end{enumerate}
We show that the conjecture is false in the sense of (H) and true in the sense of (P).

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $X_G$ and $X_L$ be independent Poisson variables with means $\mu$ and $\log64$. In population $1$ let half of the households
have size $1$ and half of them size $4$, and in population $2$ let half of them have size $2$ and half of them size $4$. Then $H_1$
is stochastically smaller than $H_2$, and $\pi_1=z_1$ and $\pi_2=z_2$. There is a number $\mu_*=0.41135\dots$ such that
\begin{enumerate}\setlength{\itemsep}{4pt}
\item[(a)] $z_1>0=z_2$ for $\frac{2560}{8491}<\mu\le\frac{1024}{3337}$,
\item[(b)] $z_1>z_2>0$ for $\frac{1024}{3337}<\mu<\mu_*$,
\item[(c)] $z_1<z_2$ for $\mu>\mu_*$.
\end{enumerate}
\end{theorem}

The generating function of a Poisson variable is log-convex, because its logarithm is linear. So Conjecture~\ref{conj} is false in
the sense of (H). The bounds in (a) are $0.3014\dots$ and $0.3068\dots$. In this case population $1$ also has the larger number of
infected persons, and not only the larger fraction, if both populations have the same number of households.

The reason is simple. Population $2$ arises from population $1$ if one person is added to every household of size $1$. No
household gets smaller. But the new persons live in small households, and a global contact now meets a household of size $4$ with
probability $\frac23$ instead of $\frac45$. If the infection always reaches the whole household, then $s_k=k$ and
$R_*=\mu_G\,\EE\HH=\mu_G\,\EE H^2/\EE H$. That the spread depends on this quotient, and not on the mean of $H$, is well known, see
\cite{BD} and \cite[(5)]{D}. The quotient is $\frac{17}5$ for population $1$ and $\frac{10}3$ for population $2$. If, however, the
persons who live alone in population $1$ move together in pairs, then nobody is added, the sizes counted by persons increase, and
the epidemic gets larger by Theorem~\ref{thm:true} below.

\begin{theorem}\label{thm:extreme}
For every $\varepsilon>0$ there are independent Poisson variables $X_G$, $X_L$ and two populations such that $H_1$ is stochastically
smaller than $H_2$, and $\pi_1>1-\varepsilon$, $z_1>1-\varepsilon$, but $\pi_2=z_2=0$.
\end{theorem}

Figure~\ref{fig} shows the example of Theorem~\ref{thm:main} and a second one, in which the effect is large although the numbers of
contacts are moderate: for $\mu_G=0.047$ we have $z_1=0.616$ and $z_2=0$.

\begin{theorem}\label{thm:true}
Let $\PP(X_L\ge1)>0$, and let $\HH_1$ be stochastically smaller than $\HH_2$, with different distributions. Then $R_*$ is smaller for
population $1$ than for population $2$, and $\pi_1\le\pi_2$. If the generating function of $X_L$ is log-convex, then also $z_1\le z_2$.

If moreover $R_*>1$ for population $2$, then $\pi_1<\pi_2$, except if $X_G\ge1$ almost surely, when $\pi_1=\pi_2=1$, and in the
log-convex case $z_1<z_2$.
\end{theorem}

So Conjecture~\ref{conj} is true in the sense of (P). (If $X_L=0$ almost surely, households do not matter, and $\pi_1=\pi_2$ and
$z_1=z_2$.) The proof needs only the two lemmas by which Ball, Britton and Neal compared
equal households of sizes $k$ and $k+1$. The next statement is about sizes counted by households. Its condition is known as the
likelihood ratio order \cite{SS}.

\begin{corollary}\label{cor}
The conclusions of Theorem~\ref{thm:true} also hold if $H_1$ and $H_2$ have different distributions and
$\PP(H_1=j)\,\PP(H_2=k)\ge\PP(H_1=k)\,\PP(H_2=j)$ for all $j<k$, that is, if $\PP(H_2=k)/\PP(H_1=k)$ does not decrease with $k$.
\end{corollary}

\begin{proof}
By \eqref{eq:bias} the same inequalities hold for $\HH_1$ and $\HH_2$. We sum them over all $j\le t<k$ and get
$\PP(\HH_1\le t)\PP(\HH_2>t)\ge\PP(\HH_1>t)\PP(\HH_2\le t)$, which means $\PP(\HH_2>t)\ge\PP(\HH_1>t)$. The distributions of $\HH_1$ and
$\HH_2$ are different by \eqref{eq:bias}. So Theorem~\ref{thm:true} can be applied.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{scope}[x=25cm,y=6cm,shift={(-0.28,0)}]
\draw[->] (0.28,0) -- (0.512,0) node[right] {$\mu_G$};
\draw[->] (0.28,0) -- (0.28,0.7) node[above] {$z$};
\foreach \x in {0.30,0.35,0.40,0.45,0.50} \draw (\x,0) -- +(0pt,-2pt) node[below] {\footnotesize $\x$};
\foreach \y in {0.2,0.4,0.6} \draw (0.28,\y) -- +(-2pt,0pt) node[left] {\footnotesize $\y$};
\draw[thick] plot coordinates {(0.2800,0.0000) (0.3015,0.0000) (0.3029,0.0082) (0.3058,0.0245) (0.3097,0.0461)
(0.3145,0.0717) (0.3200,0.1001) (0.3263,0.1306) (0.3333,0.1627) (0.3408,0.1956) (0.3490,0.2290) (0.3577,0.2625)
(0.3670,0.2957) (0.3768,0.3284) (0.3870,0.3605) (0.3978,0.3916) (0.4091,0.4218) (0.4208,0.4509) (0.4329,0.4789)
(0.4455,0.5056) (0.4585,0.5312) (0.4719,0.5556) (0.4858,0.5787) (0.5000,0.6007)};
\draw[thick,dashed] plot coordinates {(0.3015,0.0000) (0.3069,0.0000) (0.3082,0.0082) (0.3110,0.0245) (0.3148,0.0461)
(0.3195,0.0717) (0.3249,0.1002) (0.3310,0.1310) (0.3378,0.1633) (0.3451,0.1966) (0.3531,0.2305) (0.3616,0.2645)
(0.3706,0.2984) (0.3801,0.3319) (0.3901,0.3648) (0.4006,0.3970) (0.4115,0.4282) (0.4229,0.4583) (0.4347,0.4874)
(0.4470,0.5153) (0.4596,0.5421) (0.4727,0.5676) (0.4861,0.5920) (0.5000,0.6152)};
\fill (0.41135,0.42772) circle (1.6pt);
\end{scope}
\begin{scope}[shift={(7.9cm,0cm)}]
\begin{scope}[x=22cm,y=4.2cm]
\draw[->] (0,0) -- (0.262,0) node[right] {$\mu_G$};
\draw[->] (0,0) -- (0,1) node[above] {$z$};
\foreach \x in {0.05,0.10,0.15,0.20,0.25} \draw (\x,0) -- +(0pt,-2pt) node[below] {\footnotesize $\x$};
\foreach \y in {0.2,0.4,0.6,0.8} \draw (0,\y) -- +(-2pt,0pt) node[left] {\footnotesize $\y$};
\draw[thick] plot coordinates {(0.0000,0.0000) (0.0227,0.0000) (0.0239,0.0765) (0.0265,0.2030) (0.0299,0.3304)
(0.0341,0.4400) (0.0390,0.5270) (0.0445,0.5932) (0.0506,0.6422) (0.0572,0.6779) (0.0643,0.7037) (0.0720,0.7223)
(0.0801,0.7357) (0.0887,0.7454) (0.0977,0.7526) (0.1071,0.7580) (0.1170,0.7623) (0.1272,0.7657) (0.1379,0.7687)
(0.1489,0.7713) (0.1603,0.7738) (0.1721,0.7761) (0.1842,0.7784) (0.1967,0.7808) (0.2095,0.7831) (0.2227,0.7855)
(0.2362,0.7879) (0.2500,0.7903)};
\draw[thick,dashed] plot coordinates {(0.0227,0.0000) (0.0473,0.0000) (0.0484,0.0230) (0.0506,0.0662) (0.0537,0.1187)
(0.0574,0.1748) (0.0618,0.2310) (0.0667,0.2854) (0.0721,0.3371) (0.0780,0.3859) (0.0844,0.4318) (0.0912,0.4751)
(0.0985,0.5162) (0.1061,0.5552) (0.1142,0.5925) (0.1226,0.6281) (0.1314,0.6619) (0.1405,0.6939) (0.1500,0.7239)
(0.1598,0.7518) (0.1700,0.7776) (0.1805,0.8012) (0.1913,0.8227) (0.2025,0.8420) (0.2139,0.8594) (0.2256,0.8750)
(0.2377,0.8889) (0.2500,0.9012)};
\fill (0.16914,0.77554) circle (1.6pt);
\end{scope}
\end{scope}
\end{tikzpicture}
\caption{The final size $z$ against the mean number $\mu_G$ of global contacts, for population $1$ (solid) and population $2$ (dashed),
which has the stochastically larger households. Left: the example of Theorem~\ref{thm:main}. Right: $5$ percent of the households have
size $60$, the others have size $1$ in population $1$ and size $10$ in population $2$, and $X_L$ is Poisson with mean $4$. In both
examples $X_G$ is Poisson and independent of $X_L$, so that $\pi=z$. The dots mark $\mu_G=0.411$ and $\mu_G=0.169$, where both
populations have the same final size.}
\label{fig}
\end{figure}

\section{Sizes counted by households}\label{sec:example}

Let $X_G$ and $X_L$ be independent Poisson variables with means $\mu$ and $L$. In a household of size $k\ge2$ the numbers of contacts
of a person with the $k-1$ others are independent Poisson variables with mean $L/(k-1)$. So a person contacts a given other member
with probability $1-e^{-L/(k-1)}$, independently for all ordered pairs of members. If we reverse all contacts, the distribution of
the whole picture does not change. Hence $R_k$ and $S_k$ have the same distribution. Given $R_k$, the number $C_k$ is a Poisson
variable with mean $\mu R_k$, so $\EE\rho^{C_k}=\EE e^{-\mu(1-\rho)R_k}=\EE e^{-\mu(1-\rho)S_k}$, and \eqref{eq:pi} for $\rho$ is the same as
\eqref{eq:z} for $z=1-\rho$. This proves
\begin{equation}\label{eq:same}
  \pi=z\qquad\text{for independent Poisson variables $X_G$, $X_L$.}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $L=\log64$ the probability that a person contacts a given other member is $\frac{63}{64}$ in a household of size $2$ and
$1-64^{-1/3}=\frac34$ in a household of size $4$. So $S_2$ is $1$ with probability $\frac1{64}$ and $2$ otherwise. For size $4$ we
compute the distribution of $R_4$, which is the same as that of $S_4$. We have $\PP(R_4=1)=(\frac14)^3$, since the first person contacts
nobody. We have $\PP(R_4=2)=3\cdot\frac34(\frac14)^2\cdot(\frac14)^2$, since the first person contacts exactly one other person, and this one
contacts neither of the two that are left. For $R_4=3$ there are three choices of the person who is not infected. The three others do
not contact this person, which has probability $(\frac14)^3$, and the first person reaches both others, directly or one of them through the
other, which has probability $(\frac34)^2+2\cdot\frac34\cdot\frac14\cdot\frac34=\frac{27}{32}$. So the probabilities of $1,2,3$ and $4$ are
$\frac1{2048}$ times $32$, $18$, $81$ and $1917$. For $F_k(u)=\EE u^{S_k}$ this gives $F_1(u)=u$ and
\[
  F_2(u)=\frac{u+63u^2}{64},\qquad F_4(u)=\frac{32u+18u^2+81u^3+1917u^4}{2048},\qquad s_2=\frac{127}{64},\qquad s_4=\frac{7979}{2048}.
\]
By \eqref{eq:bias}, $\HH_1$ is $1$ and $4$ with probabilities $\frac15$ and $\frac45$, and $\HH_2$ is $2$ and $4$ with probabilities $\frac13$
and $\frac23$. So by \eqref{eq:R}
\[
  R_*^{(1)}=\Bigl(\frac15+\frac45\,s_4\Bigr)\mu=\frac{8491}{2560}\,\mu,\qquad
  R_*^{(2)}=\Bigl(\frac13\,s_2+\frac23\,s_4\Bigr)\mu=\frac{3337}{1024}\,\mu
\]
for the two populations, and \eqref{eq:z} is $1-z=g_i(e^{-\mu z})$ with $g_1=\frac15F_1+\frac45F_4$ and $g_2=\frac13F_2+\frac23F_4$. By
comparing coefficients we find
\begin{equation}\label{eq:diff}
  g_2(u)-g_1(u)=\frac9{5120}\,u\,(1-u)\,(71u^2+74u-112).
\end{equation}
The last factor increases for $u\ge0$ and is $0$ at $u_*=\frac1{71}(\sqrt{9321}-37)=0.83866\dots$.

Let $G_i(z)=1-z-g_i(e^{-\mu z})$. As we saw after \eqref{eq:z}, we have $z_i=0$ if $R_*^{(i)}\le1$, and otherwise $G_i$ is positive on
$(0,z_i)$ and negative on $(z_i,1]$. This proves (a), since $\frac{8491}{2560}>\frac{3337}{1024}$. Now let $\mu>\frac{1024}{3337}$. Then
$z_2>0$. Put $u=e^{-\mu z_2}$. By \eqref{eq:diff}, $G_1(z_2)=G_1(z_2)-G_2(z_2)=g_2(u)-g_1(u)$ has the sign of $u-u_*$. So $z_1>z_2$ if
$u>u_*$, and $z_1=z_2$ if $u=u_*$, and $z_1<z_2$ if $u<u_*$. For fixed $z>0$ the value $G_2(z)$ increases strictly with $\mu$. Therefore
$z_2$ increases with $\mu$, and $u=e^{-\mu z_2}$ decreases strictly. Both are continuous functions of $\mu$. If $\mu$ decreases to
$\frac{1024}{3337}$, then $z_2$ tends to $0$ and $u$ to $1$, and if $\mu$ tends to infinity, then $u$ tends to $0$. So there is exactly one
$\mu_*$ for which $u=u_*$, and (b) and (c) follow. The statement $\pi_i=z_i$ is \eqref{eq:same}.

We compute $\mu_*$. From $g_1(u_*)=g_2(u_*)$ we get $2F_4(u_*)=5F_2(u_*)-3u_*$ and $g_2(u_*)=2F_2(u_*)-u_*$. So for $\mu=\mu_*$
\[
  z_1=z_2=1-2F_2(u_*)+u_*=\frac{(1-u_*)(32+63u_*)}{32}=0.42771\dots,\qquad \mu_*=\frac{\log(1/u_*)}{z_2}=0.41135\dots. \qedhere
\]
\end{proof}

The same effect occurs in general. If $L$ tends to infinity, then the probability that all members of a household of size $k$ contact each
other tends to $1$, and so $s_k$ tends to $k$. Now suppose that
\begin{equation}\label{eq:criterion}
  \EE\HH_1=\frac{\EE H_1^2}{\EE H_1}>\frac{\EE H_2^2}{\EE H_2}=\EE\HH_2,
\end{equation}
where the equalities follow from \eqref{eq:bias}. If $L$ is large enough, then $R_*/\mu$ is larger for population $1$ than for population $2$ by
\eqref{eq:R}, and for some $\mu$ we have $R_*>1$ for population $1$ and $R_*<1$ for population $2$. Then $\pi_1=z_1>0=z_2=\pi_2$. For
example, let $H_1$ be $a$ or $h$ and $H_2$ be $b$ or $h$, each with probability $\frac12$, where $a<b<h$. Then $H_1$ is stochastically
smaller than $H_2$, but \eqref{eq:criterion} holds if and only if $h^2>(a+b)h+ab$. For $a=1$ and $b=2$ this means $h\ge4$. Persons who live
alone are not essential for the effect, since the sizes $2$, $7$ against $3$, $7$ are another example. Moreover, the argument only uses that
the infection reaches the whole household with probability close to $1$. So the same happens in models in which the number of local
contacts grows with the size of the household.

\section{The failure can be as strong as possible}\label{sec:extreme}

\begin{proof}[Proof of Theorem~\ref{thm:extreme}]
Let $N\ge9$ be an integer and $h=N^3$. Let $H_1$ be $1$ and $H_2$ be $N^2$ with probability $1-N^{-2}$, and let both be $h$ with
probability $N^{-2}$. Then $H_1$ is stochastically smaller than $H_2$. Let $X_G$ and $X_L$ be independent Poisson variables with means
$\mu=1/(2N^2)$ and $L=h\log(Nh^2)$. By \eqref{eq:same} it is enough to show $z_2=0$ and $z_1>1-3/N$.

For population $2$ we have, since $s_k\le k$,
\[
  R_*\le\mu\,\EE\HH_2=\mu\,\frac{\EE H_2^2}{\EE H_2}=\frac1{2N^2}\cdot\frac{(1-N^{-2})N^4+N^4}{(1-N^{-2})N^2+N}=\frac{2N^2-1}{2N^2+2N-2}<1 ,
\]
and so $z_2=0$. In population $1$ a random person lives alone with probability
\[
  \PP(\HH_1=1)=\frac{1-N^{-2}}{1-N^{-2}+N}<\frac1N .
\]
In a household of size $h$ a person fails to contact a given other member with probability $e^{-L/(h-1)}<e^{-L/h}=1/(Nh^2)$. There are
$h(h-1)$ ordered pairs, so with probability more than $1-1/N$ all members contact each other, and then $S_h=h$. Moreover $\mu h=N/2$.
Hence the right side of \eqref{eq:z} is less than
\[
  \PP(\HH_1=1)+\PP(S_h<h)+e^{-\mu zh}<\frac2N+e^{-Nz/2}.
\]
For $z=1-3/N\ge\frac23$ this is at most $2/N+e^{-N/3}<3/N=1-z$, because $e^{N/3}>N$ for $N\ge9$. So the left side of \eqref{eq:z} is larger
than the right side at $z=1-3/N$, and therefore $z_1>1-3/N$.
\end{proof}

\section{Sizes counted by persons}\label{sec:persons}

Lemmas~\ref{lem:C} and~\ref{lem:S} are due to Ball, Britton and Neal. We give the proofs in full, because we need to know when the
inequalities are strict. Both use the same Markov chain. If $y$ members of a household of size $k$ are known, and a known member
contacts a random other member, then this member is new with probability $\frac{k-y}{k-1}$.

\begin{lemma}\label{lem:chain}
For $k\ge2$ consider the Markov chain on $\{1,\dots,k\}$ that moves from $y$ to $y+1$ with probability $\frac{k-y}{k-1}$ and stays at
$y$ otherwise. Let the chain for $k$ start at $y$ and the chain for $k+1$ at $y'\ge y$. Then both can be defined together in such a way
that the second one is never smaller than the first one.
\end{lemma}

\begin{proof}
For every step we use one uniform random number from $[0,1]$ for both chains, and a chain moves if this number is at most its
probability to move. If both chains are at the same place $y$, then the second one moves whenever the first one does, because
$\frac{k+1-y}k=1-\frac{y-1}k\ge1-\frac{y-1}{k-1}=\frac{k-y}{k-1}$. If the second one is ahead, one step cannot change the order.
\end{proof}

\begin{lemma}[{\cite[Lemma 5.1]{BBN}}]\label{lem:C}
Let $\PP(X_L\ge1)>0$ and $k\ge1$. Then $C_k$ is stochastically smaller than $C_{k+1}$. Moreover $\EE x^{C_{k+1}}<\EE x^{C_k}$ for $0<x<1$,
and $s_k<s_{k+1}$.
\end{lemma}

\begin{proof}
Let $(X_G^{(i)},X_L^{(i)})$ for $i=1,2,\dots$ be independent copies of $(X_G,X_L)$. In both households we handle the infected persons one
after the other, in the order of their infection, and give the $i$th pair to the $i$th infected person. Let $k\ge2$. The number of
infected persons moves like the chain of Lemma~\ref{lem:chain} that starts at $1$, with one step for every local contact, and it stops
when all infected persons have been handled. We couple the chains for $k$ and $k+1$ as in the lemma. In both households the $i$th
person makes the contacts with the numbers from $X_L^{(1)}+\dots+X_L^{(i-1)}+1$ to $X_L^{(1)}+\dots+X_L^{(i)}$. So as long as the epidemic in
the smaller household has not ended, there are at least as many infected persons in the larger one, and the epidemic there has not
ended either. Hence $R_k\le R_{k+1}$, and $C_k=\sum_{i\le R_k}X_G^{(i)}\le C_{k+1}$. For $k=1$ this is clear, since $R_1=1$.

We show that $C_k<C_{k+1}$ with positive probability. For $k=1$ this happens if $X_L^{(1)}\ge1$ and $X_G^{(2)}\ge1$. For $k\ge2$ let
$X_L^{(1)}\ge1$ and $X_L^{(2)}\ge1$. The first contact infects a second person in both households. With positive probability the second
contact infects a new person in the larger household but not in the smaller one, because $\frac{k-1}k>\frac{k-2}{k-1}$, and all further
contacts of the first two persons infect nobody in the smaller one. Then $R_k=2$ and $R_{k+1}\ge3$. This event does not depend on
$X_G^{(3)}$. If it occurs and $X_G^{(3)}\ge1$, then $C_k<C_{k+1}$. This proves the inequality for $\EE x^{C_k}$. For $X_G=1$ we have
$C_k=R_k$, and we get $s_k=\EE R_k<\EE R_{k+1}=s_{k+1}$.
\end{proof}

\begin{lemma}[see the proof of {\cite[Lemma 5.3]{BBN}}]\label{lem:S}
Let $\PP(X_L\ge1)>0$, let the generating function $f$ of $X_L$ be log-convex, and let $k\ge1$. Then $S_k$ is stochastically smaller than
$S_{k+1}$, and $\EE e^{-tS_{k+1}}<\EE e^{-tS_k}$ for all $t>0$.
\end{lemma}

\begin{proof}
We have $S_1=1\le S_2$. Let $k\ge2$. Note that $f(0)>0$, since otherwise $\log f$ would not be convex on $[0,1]$. We find the
susceptibility set of a person in a household of size $k$ step by step. At the beginning only this person is found. In every step we take
a found person $b$ who has not been taken before, and find all persons who contact $b$ and have not been found before. The search ends when
all found persons have been taken. Then the susceptibility set is found, and $S_k$ is the number of steps.

The local contacts of a person avoid $j$ given other members with probability $f\bigl(1-\frac j{k-1}\bigr)$. All that we know after $j$ steps
about the contacts of a person who has not been found is that they avoid the $j$ persons taken so far. So in step $j+1\le k-1$ every such
person is found with probability $1-q_j$, independently of the others, where $q_j=f\bigl(1-\frac{j+1}{k-1}\bigr)/f\bigl(1-\frac j{k-1}\bigr)$. Let
$g(x)=-\log f(1-x)$. This is a concave function on $[0,1]$, and
\[
  \lambda_j=-(k-1)\log q_j=(k-1)\Bigl(g\Bigl(\frac{j+1}{k-1}\Bigr)-g\Bigl(\frac j{k-1}\Bigr)\Bigr)
\]
is the slope of its chord over the interval from $\frac j{k-1}$ to $\frac{j+1}{k-1}$. If $k$ is replaced by $k+1$, neither end of this
interval moves to the right. So $\lambda_j$ does not decrease.

Step $j+1$ can be carried out as follows. We throw a random number of balls, Poisson distributed with mean $\lambda_j$, independently into
$k-1$ boxes with equal probabilities. There is one box for every member except $b$. The numbers of balls in the boxes are independent
Poisson variables with mean $-\log q_j$, so a box stays empty with probability $q_j$. A person who was not found before is found now if the
box of this person is not empty. If $y$ persons are found already, including those found through earlier balls of this step, then the
next ball finds a new person with probability $\frac{k-y}{k-1}$. This is the chain of Lemma~\ref{lem:chain}, with one step for every ball.
For the household of size $k+1$ we can choose the number of balls in step $j+1$ such that it is at least as large. We couple the chains as
in the lemma, and the additional balls can only find more persons. So as long as the search in the smaller household has not ended, at
least as many persons have been found in the larger one, and the search there has not ended either. This gives $S_k\le S_{k+1}$.

By \eqref{eq:means} and Lemma~\ref{lem:C} we have $\EE S_k=s_k<s_{k+1}=\EE S_{k+1}$. So $S_k<S_{k+1}$ with positive probability, and the strict
inequality follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:true}]
Let $\varphi$ be a strictly decreasing function on the positive integers. Then
\begin{equation}\label{eq:parts}
  \EE\varphi(\HH_1)-\EE\varphi(\HH_2)=\sum_{k\ge1}\bigl(\varphi(k)-\varphi(k+1)\bigr)\bigl(\PP(\HH_2>k)-\PP(\HH_1>k)\bigr)>0,
\end{equation}
because no term is negative and the distributions are different. With $\varphi(k)=-s_k$ this is the statement about $R_*$.

Let $\Phi_i(x)$ be the right side of \eqref{eq:pi} for population $i$, with $x$ in place of $\rho$, and let $\rho_i=1-\pi_i$. By
Lemma~\ref{lem:C} and \eqref{eq:parts}, $\Phi_2(x)<\Phi_1(x)$ for $0<x<1$. If $X_G\ge1$ almost surely, then $\Phi_1(0)=\Phi_2(0)=0$ and
$\pi_1=\pi_2=1$. Otherwise $\Phi_1(0)>0$, because with positive probability all persons infected in a household have $X_G=0$, and so
$\rho_1>0$. If $\rho_1<1$, then $\Phi_2(\rho_1)<\Phi_1(\rho_1)=\rho_1$ and $\Phi_2(0)\ge0$, hence $\rho_2<\rho_1$. If $\rho_1=1$, then
$\rho_2\le\rho_1$, with strict inequality if $R_*>1$ for population $2$.

Let the generating function of $X_L$ be log-convex, and let $G_i(z)$ be the left side of \eqref{eq:z} minus the right side, for
population $i$. By Lemma~\ref{lem:S} and \eqref{eq:parts}, $G_2(z)>G_1(z)$ for $z>0$. If $z_1>0$, then $G_2(z_1)>G_1(z_1)=0>G_2(1)$, so
\eqref{eq:z} has a solution between $z_1$ and $1$ for population $2$, and $z_2>z_1$. If $z_1=0$, then $z_2\ge z_1$, with strict
inequality if $R_*>1$ for population $2$.
\end{proof}

What remains open is the exact condition. Which relation between two household size distributions is equivalent to $\pi_1\le\pi_2$ and
$z_1\le z_2$ for all pairs $(X_G,X_L)$ for which the generating function of $X_L$ is log-convex? By Theorem~\ref{thm:true} it is sufficient
that $\HH_1$ is stochastically smaller than $\HH_2$, and by the end of Section~\ref{sec:example} it is necessary that
$\EE\HH_1\le\EE\HH_2$.

\section{Programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, and run for less than a
minute each. No proof depends on them. The program \file{verify.py} goes through all possible contacts in households of up to $4$
persons, for $11$ distributions of $X_L$, and finds the distributions of $R_k$ and $S_k$ with exact fractions. It checks the numbers and the
identity \eqref{eq:diff} in the proof of Theorem~\ref{thm:main}, compares $z_1$ and $z_2$ for many values of $\mu$, and tests the lemmas for
households of up to $8$ persons and the other results for many examples. The program \file{second\_check.py} shares no code with the
first one. It gets the distributions of $R_k$ and $S_k$ from systems of linear equations, solves \eqref{eq:z} by iteration, and runs the
epidemic by its rules in populations of about $240000$ persons, for the second example of Figure~\ref{fig}. Both programs compare their
results with the numbers in the file \file{values.json}, which belong to Figure~\ref{fig}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}